\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Minimum Spanning Trees: Cut and Cycle Properties, Exchange Optimality, and Correctness of Kruskal's and Prim's Algorithms in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{SpanningTrees.lean}, namespace \texttt{MinimumSpanningTrees}) of the combinatorial foundations and classical greedy algorithms for minimum spanning trees (MSTs) on finite undirected weighted graphs. Starting from explicit finite edge lists over $\mathrm{Fin}\,n$ with natural-number weights, we machine-check: (i) walks, edge-simple trails, reachability, connectivity, acyclicity, forests, and spanning trees, establishing via connected-component counting that every forest on $n \ge 1$ vertices has at most $n-1$ edges and every spanning tree has exactly $n-1$ edges (with both converses); (ii) the tree addition/deletion exchange lemma, proving that adding an edge $e \notin T$ to a spanning tree creates a unique fundamental cycle and that deleting any edge on that cycle restores a spanning tree with the exact weight-balance identity $w(T') + w(f) = w(T) + w(e)$; (iii) a generalized cut-exchange lemma yielding both the existential Cut Property, the Strict Cut Property, and the Cycle Property; (iv) a computable breadth-first reachability test proven sound and complete, together with existence of spanning trees and MSTs on every connected graph; and (v) complete correctness and optimality proofs for both Kruskal's algorithm (via non-decreasing insertion sort and cut-exchange induction) and Prim's algorithm (via repeated minimum-crossing-edge selection and direct induction from the Cut Property). All 25 audited headline declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide} calls, and only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}
Minimum spanning trees (MSTs) are among the most fundamental structures in combinatorial optimization and algorithm design \cite{cormen2022,kleinberg2006}. Their theory is governed by a remarkably clean interaction between graph-theoretic matroid exchange (adding a non-tree edge creates a unique fundamental cycle), cut and cycle optimality criteria, and two iconic greedy algorithms due to Kruskal \cite{kruskal1956} and Prim \cite{prim1957} (building on the classical work of Boruvka \cite{boruvka1926} and Jarnik \cite{jarnik1930}).

This paper accompanies a single-file, zero-dependency Lean~4.37.1 formalization (\texttt{SpanningTrees.lean}, namespace \texttt{MinimumSpanningTrees}) comprising 1{,}831 lines with no Mathlib or external imports. Every theorem is checked directly by the Lean~4.37.1 kernel; the verbatim verification output and \texttt{\#print axioms} audit of 25 headline declarations are archived in \texttt{anc/verification.log}.

\section{Graphs, Walks, Trails, and Spanning Trees}

We model a finite undirected weighted graph on vertex set $V = \mathrm{Fin}\,n$ as a finite list of edges $G : \mathrm{List}\,(\mathrm{Edge}\,n)$, where each edge $e = (u, v, w)$ carries distinct endpoints $u, v : \mathrm{Fin}\,n$ ($u \neq v$) and a natural-number weight $w \in \mathbb{N}$. Total weight is defined structurally by $\mathrm{totalWeight}([]) = 0$ and $\mathrm{totalWeight}(e :: es) = e.w + \mathrm{totalWeight}(es)$, which is invariant under permutation (\texttt{totalWeight\_perm}) and satisfies $\mathrm{totalWeight}(l.\mathrm{erase}\,e) + e.w = \mathrm{totalWeight}(l)$ whenever $e \in l$ (\texttt{totalWeight\_erase\_add}).

\begin{definition}[Adjacency, Cuts, Walks, Trails, and Acyclicity]
\leavevmode
\begin{itemize}
\item An edge $e$ \emph{connects} $a$ and $b$ (\texttt{Edge.connects}) if $(e.u = a \land e.v = b)$ or $(e.u = b \land e.v = a)$.
\item Given a vertex predicate (cut) $S : \mathrm{Fin}\,n \to \mathsf{Prop}$, an edge $e$ \emph{crosses} $S$ (\texttt{Edge.crosses}) if $(S(e.u) \land \neg S(e.v))$ or $(\neg S(e.u) \land S(e.v))$.
\item A \emph{walk} in $E$ from $a$ to $b$ along edge list $p$ (\texttt{Walk E a b p}) is defined inductively from \texttt{nil} and \texttt{cons}. It is a \emph{trail} (\texttt{Trail E a b p}) if $p$ is duplicate-free ($p.\mathrm{Nodup}$). Vertices $a, b$ are \emph{reachable} (\texttt{Reach E a b}) if some walk connects them.
\item An edge list $E$ is \emph{connected} (\texttt{Connected E}) if every pair of vertices is mutually reachable, and \emph{acyclic} (\texttt{Acyclic E}) if no non-empty closed trail exists in $E$.
\item A \emph{forest} of $G$ (\texttt{Forest G T}) is a duplicate-free acyclic edge sublist $T \subseteq G$. A \emph{spanning tree} (\texttt{SpanningTree G T}) is a connected forest of $G$, and a \emph{minimum spanning tree} (\texttt{IsMST G T}) is a spanning tree minimizing $\mathrm{totalWeight}$ over all spanning trees of $G$.
\end{itemize}
\end{definition}

Using edge-simple trails automatically rules out 2-cycles formed by parallel distinct edges between the same endpoints. Two structural walk lemmas drive the rest of the development:
\begin{enumerate}
\item \emph{Cut-crossing lemma} (\texttt{Walk.exists\_crossing}): if a walk from $a$ to $b$ satisfies $S(a)$ and $\neg S(b)$, then some edge along the walk crosses $S$.
\item \emph{Edge-splitting lemma} (\texttt{Walk.split\_at\_edge}): splitting a trail $p$ from $a$ to $b$ at any edge $e \in p$ produces endpoints $x, y$ with $e.\mathrm{connects}\,x\,y$ and two disjoint, duplicate-free subwalks $p_1 : a \leadsto x$ and $p_2 : y \leadsto b$ inside $E.\mathrm{erase}\,e$ partitioning $p \setminus \{e\}$.
\end{enumerate}

From \texttt{Walk.split\_at\_edge} we also obtain \texttt{Walk.shorten\_aux}, converting any walk into a trail using a subset of its edges, and the exact acyclicity characterization (\texttt{acyclic\_cons\_iff}): for $e \notin E$,
\[
\mathrm{Acyclic}(e :: E) \iff \mathrm{Acyclic}(E) \land \neg \mathrm{Reach}(E, e.u, e.v).
\]

\section{Connected Components and Spanning Tree Cardinality}

To prove $|T| = n - 1$ cleanly without vertex contraction or leaf-induction boilerplate, we count connected components by their minimum-indexed vertex representatives:
\[
\mathrm{isMinInComp}(E, v) \iff \forall u : \mathrm{Fin}\,n,\; u < v \implies \neg \mathrm{Reach}(E, u, v),
\]
and define $\mathrm{numComponents}(E)$ as the number of vertices in $\mathrm{Fin}\,n$ satisfying $\mathrm{isMinInComp}(E, \cdot)$. This yields:
\begin{itemize}
\item $\mathrm{numComponents}([]) = n$ (\texttt{numComponents\_nil}), and if $E$ is connected with $n \ge 1$ then $\mathrm{numComponents}(E) = 1$ (\texttt{numComponents\_of\_connected}).
\item Adding an edge $e$ leaves $\mathrm{numComponents}$ unchanged when $\mathrm{Reach}(E, e.u, e.v)$ (\texttt{numComponents\_cons\_of\_reach}), and decreases it by exactly $1$ otherwise (\texttt{numComponents\_cons\_of\_not\_reach}), because the larger of the two component minima stops being minimal while all other vertices preserve their minimality status.
\end{itemize}

\begin{theorem}[Component--Edge Conservation and Spanning Tree Size]
For every edge list $E$ on $\mathrm{Fin}\,n$, we have $\mathrm{numComponents}(E) + |E| \ge n$ (\texttt{numComponents\_add\_length\_ge}), with equality if and only if $E$ is duplicate-free and acyclic (\texttt{numComponents\_add\_length\_eq\_of\_acyclic}, \texttt{nodup\_acyclic\_of\_numComponents\_add\_length\_eq}). Consequently, for $n \ge 1$:
\begin{enumerate}
\item Every forest $T$ of $G$ satisfies $|T| \le n - 1$ (\texttt{forest\_length\_le}).
\item Every spanning tree $T$ of $G$ satisfies $|T| = n - 1$ (\texttt{spanningTree\_length}).
\item A forest of size $n - 1$ is a spanning tree (\texttt{spanningTree\_of\_forest\_length}), and a connected subgraph of $G$ of size $n - 1$ is a spanning tree (\texttt{spanningTree\_of\_connected\_length}).
\item Deleting any edge $f \in T$ from a spanning tree disconnects its endpoints (\texttt{spanningTree\_erase\_not\_reach}).
\end{enumerate}
\end{theorem}

\section{Exchange Lemma, Cut Property, and Cycle Property}

\begin{theorem}[Unique Trails and Unique Fundamental Cycle]
Let $T$ be a spanning tree of $G$.
\begin{enumerate}
\item For any vertices $a, b \in \mathrm{Fin}\,n$, there exists a trail $p$ in $T$ from $a$ to $b$ that is unique up to permutation (\texttt{tree\_unique\_trail}).
\item For any edge $e \notin T$, let $p$ be the unique trail in $T$ from $e.v$ to $e.u$. Then $e :: p$ is a non-empty closed trail in $e :: T$, and every non-empty closed trail $c$ in $e :: T$ has the exact same edge membership as $e :: p$ (\texttt{tree\_unique\_cycle}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), if two trails $p_1, p_2$ between $a$ and $b$ differed by some edge $f \in p_1 \setminus p_2$, splitting $p_1$ at $f$ and routing through $p_2$ would connect $f.u$ and $f.v$ in $T.\mathrm{erase}\,f$, contradicting \texttt{spanningTree\_erase\_not\_reach}. Equal membership of duplicate-free lists implies equal length and hence permutation equivalence (\texttt{subset\_of\_nodup\_length\_eq\_perm}). For (2), any non-empty closed trail $c$ in $e :: T$ must contain $e$ by acyclicity of $T$; splitting $c$ at $e$ yields a trail in $T$ between $e.v$ and $e.u$, which is a permutation of $p$ (or $p.\mathrm{reverse}$) by (1).
\end{proof}

\begin{theorem}[Tree Addition/Deletion Exchange Lemma (\texttt{tree\_exchange})]
Let $T$ be a spanning tree of $G$, let $e \in G \setminus T$, let $p$ be the unique trail in $T$ from $e.v$ to $e.u$, and let $f \in p$. Then $T' = e :: (T.\mathrm{erase}\,f)$ is a spanning tree of $G$ satisfying
\[
\mathrm{totalWeight}(T') + f.w = \mathrm{totalWeight}(T) + e.w.
\]
\end{theorem}
\begin{proof}
Splitting $p$ at $f$ and bridging its endpoints via $e$ shows that $f.u$ and $f.v$ remain reachable in $T'$. Hence every edge of $T$ has mutually reachable endpoints in $T'$, so $T'$ is connected. Since $|T'| = |T| = n - 1$, \texttt{spanningTree\_of\_connected\_length} concludes that $T'$ is a spanning tree. The weight identity follows directly from \texttt{totalWeight\_erase\_add}.
\end{proof}

Our main bridge between the exchange lemma and both greedy algorithms is a single generalized cut-exchange principle.

\begin{theorem}[Generalized Cut Exchange, Cut Property, and Strict Cut Property]
Let $G$ be a graph, $S : \mathrm{Fin}\,n \to \mathsf{Prop}$ a cut, and $e \in G$ an edge crossing $S$.
\begin{enumerate}
\item (\texttt{cut\_exchange}) Suppose $T$ is an MST of $G$, $\mathrm{acc} \subseteq T$ contains no edge crossing $S$, and $e.w \le e'.w$ for every $e' \in G$ crossing $S$. Then there exists an MST $T'$ of $G$ with $e \in T'$ and $\mathrm{acc} \subseteq T'$.
\item (\texttt{cut\_property}) If $G$ admits an MST and $e$ has minimum weight among all edges of $G$ crossing $S$, then some MST of $G$ contains $e$.
\item (\texttt{cut\_property\_strict}) If $e.w < e'.w$ for every edge $e' \in G$ crossing $S$ with $e' \neq e$, then every MST of $G$ contains $e$.
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), if $e \in T$ we take $T' = T$. Otherwise, let $p$ be the unique trail in $T$ from $e.v$ to $e.u$. Because $e$ crosses $S$, \texttt{Walk.exists\_crossing} produces an edge $f \in p$ crossing $S$. Since no edge of $\mathrm{acc}$ crosses $S$, we have $f \notin \mathrm{acc}$. Applying \texttt{tree\_exchange} gives a spanning tree $T' = e :: (T.\mathrm{erase}\,f)$ containing both $e$ and $\mathrm{acc}$, with $\mathrm{totalWeight}(T') \le \mathrm{totalWeight}(T)$ because $e.w \le f.w$; hence $T'$ is an MST. Setting $\mathrm{acc} = []$ yields (2). For (3), the same argument with $e \notin T$ yields $f \neq e$ and $e.w < f.w$, contradicting the minimality of $T$.
\end{proof}

\begin{theorem}[Cycle Property (\texttt{cycle\_property})]
Let $c$ be a trail in $G$ forming a cycle (from some vertex $a$ to $a$), and suppose $e \in c$ is strictly heavier than every other edge of $c$ ($\forall f \in c,\, f \neq e \implies f.w < e.w$). Then no MST of $G$ contains $e$.
\end{theorem}
\begin{proof}
Suppose for contradiction that an MST $T$ contains $e$. Deleting $e$ from $T$ disconnects $e.u$ from $e.v$ (\texttt{spanningTree\_erase\_not\_reach}), defining the cut $S(v) \iff \mathrm{Reach}(T.\mathrm{erase}\,e, e.u, v)$ with $S(e.u)$ and $\neg S(e.v)$. Splitting the cycle $c$ at $e$ leaves a walk between $e.u$ and $e.v$ using only edges in $c \setminus \{e\}$. By \texttt{Walk.exists\_crossing}, some $f \in c$ with $f \neq e$ crosses $S$. Thus $f \notin T.\mathrm{erase}\,e$ and hence $f \notin T$. Moreover, the unique trail $p$ in $T$ between $f.v$ and $f.u$ must cross $S$ and therefore contains $e$. Exchanging $f$ in for $e$ via \texttt{tree\_exchange} yields a spanning tree $T' = f :: (T.\mathrm{erase}\,e)$ with $\mathrm{totalWeight}(T') < \mathrm{totalWeight}(T)$, contradicting the minimality of $T$.
\end{proof}

\section{Computable Reachability, Kruskal's Algorithm, and Prim's Algorithm}

To ensure that our algorithms are genuinely executable definitions (without relying on classical choice), we define a breadth-first reachability test \texttt{reachBool E a b} iterating one-step frontier expansion (\texttt{stepReach}) for $n$ steps starting from $[a]$. We prove soundness (\texttt{reach\_of\_mem\_reachSet}) by induction on step count and completeness (\texttt{reachSet\_complete\_step}) via a pigeonhole stabilization argument over $\mathrm{Fin}\,n$: if every step $j \le n$ added a new vertex, the frontier would contain at least $n + 1$ distinct elements of $\mathrm{Fin}\,n$. This yields \texttt{reachBool\_eq\_true\_iff}: $\mathrm{reachBool}\,E\,a\,b = \mathsf{true} \iff \mathrm{Reach}\,E\,a\,b$.

We also prove that every connected graph admits a spanning tree (\texttt{exists\_spanningTree}, by building a maximal forest) and an MST (\texttt{exists\_mst}, by induction on the weight bound $w \in \mathbb{N}$).

\subsection{Kruskal's Algorithm}
We sort the edge list $G$ in non-decreasing weight order via insertion sort (\texttt{sortEdges}), proving permutation equivalence (\texttt{sortEdges\_perm}) and pairwise monotonicity (\texttt{sortEdges\_sorted}). Then \texttt{kruskal G} runs \texttt{kruskalGo (sortEdges G) []}, skipping an edge $e$ when \texttt{reachBool acc e.u e.v = true} and prepending $e$ to $\mathrm{acc}$ otherwise.

\begin{theorem}[Correctness and Optimality of Kruskal's Algorithm]
Let $G$ be a connected graph on $\mathrm{Fin}\,n$.
\begin{enumerate}
\item (\texttt{kruskal\_is\_spanning\_tree}) $\mathrm{kruskal}\,G$ is a spanning tree of $G$.
\item (\texttt{kruskal\_optimal}) For $n \ge 1$, $\mathrm{kruskal}\,G$ is a minimum spanning tree of $G$.
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), \texttt{kruskalGo\_invariant} maintains that $\mathrm{acc}$ is a forest of $G$ and that every processed edge has mutually reachable endpoints in the final output. Since every edge of $G$ appears in $\mathrm{sortEdges}\,G$, connectivity of $G$ transfers to $\mathrm{kruskal}\,G$.

For (2), \texttt{kruskalGo\_optimal\_inv} maintains the invariant that every edge $g \in G$ is either still in the remaining sorted list or already connected in $\mathrm{acc}$, and that some MST $T$ of $G$ satisfies $\mathrm{acc} \subseteq T$. When an edge $e$ is accepted ($\neg \mathrm{Reach}(\mathrm{acc}, e.u, e.v)$), consider the cut $S(v) \iff \mathrm{Reach}(\mathrm{acc}, e.u, v)$. No edge in $\mathrm{acc}$ or previously discarded edge crosses $S$, so every edge of $G$ crossing $S$ lies in $e :: \mathrm{rest}$ and hence has weight at least $e.w$ by sortedness. Applying \texttt{cut\_exchange} produces an MST $T'$ containing $e :: \mathrm{acc}$. Upon termination, $\mathrm{kruskal}\,G$ is a spanning tree contained in some MST $T$; both have length $n - 1$ and are duplicate-free, so $\mathrm{kruskal}\,G$ is a permutation of $T$ and shares its minimum total weight.
\end{proof}

\subsection{Prim's Algorithm}
Given a visited vertex list $\mathrm{vis}$, \texttt{minCrossingEdge G vis} folds over the filtered list of edges in $G$ crossing $(\mathrm{vis}, \mathrm{vis}^c)$ to return a minimum-weight crossing edge (or \texttt{none} if none exists), with exact specifications \texttt{minCrossingEdge\_none\_iff} and \texttt{minCrossingEdge\_spec}. Starting from $\mathrm{vis} = [0]$ and $\mathrm{acc} = []$, \texttt{prim G hn} executes $n - 1$ steps of \texttt{primGo}, each time adding the selected crossing edge $e$ to $\mathrm{acc}$ and its unvisited endpoint to $\mathrm{vis}$.

\begin{theorem}[Correctness and Optimality of Prim's Algorithm]
Let $G$ be a connected graph on $\mathrm{Fin}\,n$ with $n \ge 1$.
\begin{enumerate}
\item (\texttt{prim\_is\_spanning\_tree}) $\mathrm{prim}\,G\,hn$ is a spanning tree of $G$.
\item (\texttt{prim\_optimal}) $\mathrm{prim}\,G\,hn$ is a minimum spanning tree of $G$.
\end{enumerate}
\end{theorem}
\begin{proof}
We prove both claims simultaneously via \texttt{primGo\_invariant}, maintaining: (a) $\mathrm{vis}$ is duplicate-free and non-empty; (b) $\mathrm{acc}$ is a forest of $G$ whose edges have both endpoints in $\mathrm{vis}$; (c) $|\mathrm{acc}| + 1 = |\mathrm{vis}|$ and $|\mathrm{vis}| + \mathrm{fuel} = n$; and (d) some MST $T$ contains $\mathrm{acc}$. While $\mathrm{fuel} > 0$, we have $|\mathrm{vis}| < n$, so connectivity guarantees at least one vertex outside $\mathrm{vis}$ and hence a crossing edge $e = \mathrm{minCrossingEdge}\,G\,\mathrm{vis}$. Because $e$ crosses $\mathrm{vis}$ while no edge of $\mathrm{acc}$ does, $e$ cannot close a cycle in $\mathrm{acc}$, and its unvisited endpoint is fresh. Moreover, \texttt{cut\_exchange} directly extends $T$ to an MST $T'$ containing $e :: \mathrm{acc}$. When $\mathrm{fuel} = 0$, we have $|\mathrm{acc}| = n - 1$, so \texttt{spanningTree\_of\_forest\_length} establishes that $\mathrm{prim}\,G\,hn$ is a spanning tree; being a subset of an MST $T$ of the same cardinality $n - 1$, it is a permutation of $T$ and therefore an MST.
\end{proof}

\section{Formal Verification and Axiom Audit}

The formalization in \texttt{SpanningTrees.lean} was verified directly using Lean~4.37.1 (\texttt{arm64-apple-darwin24.6.0}, commit \texttt{6be762c4573d467cf3159beda61a8e74cc269a36}). It compiles with zero errors, zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide} calls, and zero custom axioms. Table~\ref{tab:axioms} summarizes the verbatim \texttt{\#print axioms} output archived in \texttt{anc/verification.log}.

\begin{table}[ht]
\centering
\caption{Axiom dependencies of all 25 audited declarations in \texttt{SpanningTrees.lean} (namespace \texttt{MinimumSpanningTrees}). All three listed axioms are standard Lean~4 kernel axioms.}
\label{tab:axioms}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Declaration & Axioms Used \\
\midrule
\texttt{totalWeight\_perm} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{Walk.exists\_crossing} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{Walk.split\_at\_edge} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{acyclic\_cons\_iff} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{numComponents\_cons\_of\_not\_reach} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{forest\_length\_le} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{spanningTree\_length} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{spanningTree\_of\_forest\_length} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{spanningTree\_of\_connected\_length} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{spanningTree\_erase\_not\_reach} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{tree\_unique\_trail} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{tree\_unique\_cycle} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{tree\_exchange} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{cut\_exchange} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{cut\_property} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{cut\_property\_strict} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{cycle\_property} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{reachBool\_eq\_true\_iff} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{exists\_spanningTree} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{exists\_mst} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{sortEdges\_sorted} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{kruskal\_is\_spanning\_tree} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{kruskal\_optimal} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{prim\_is\_spanning\_tree} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{prim\_optimal} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Transparent AI Disclosure.}
This manuscript and the accompanying Lean~4.37.1 formalization (\texttt{SpanningTrees.lean}) were generated with AI assistance (Google Gemini via Antigravity) and contributed by Jaden Wong without claiming human authorship. Every formal statement and proof was machine-checked by Lean~4.37.1, as documented verbatim in \texttt{anc/verification.log}.

\end{document}